\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXrevision\else\ifdefined\luatexversion\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{xurl}
\usepackage[unicode,hidelinks,pdfauthor={Changlong Du},pdfcreator={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}{Remark}[section]

\numberwithin{equation}{section}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\E}{\mathbb{E}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\bfh}{\mathbf{h}}

\title[Chowla Correlations with Varying Shifts in Characteristic Two]{Uniform Exponential Bounds\\ for Chowla Correlations with Varying Shifts\\ over Every Finite Field of Characteristic Two}

\author[Changlong Du]{Changlong Du}
\address{Independent Researcher \textup{(ORCID: \texttt{0000-0002-2506-2270})}}
\email{duchanglong666@gmail.com}


\begin{document}
\hypersetup{pdftitle={Uniform Exponential Bounds for Chowla Correlations with Varying Shifts over Every Finite Field of Characteristic Two}}
\ifdefined\XeTeXrevision\fi

\newcommand{\V}{V}
\newcommand{\fg}{f_{\nu,\bfh}}
\newcommand{\calP}{\mathcal P}
\newcommand{\base}{\mathcal A}
\begin{abstract}
Let $\nu$ be the M\"obius or the Liouville function on $\Fq[T]$. For each $k\ge1$ there are $\delta_k>0$ and $n_0(k)$ such that
\[
 \left|q^{-n}\sum_{\substack{F\ {\rm monic}\\ \deg F=n}}\chi(F)
             \prod_{i=1}^k\nu(F+h_i)\right|\le q^{-\delta_k n}
\]
for every power $q\ge2$ of $2$, every $n\ge n_0(k)$, all pairwise distinct shifts of degree below $n$, and every additive character $\chi$. Since the threshold depends only on $k$, the same $n_0(k)$ serves all fields of characteristic two and all such shifts. For $\nu=\mu$ and $k=1,2$ every exponent below $1/74$ and $1/4114$, respectively, is admissible. We average over irreducible multipliers $\pi$, weighting each by the number of ways to mark a large prime in the derivative of every $\pi(F+h_i)$; after centring, these weights are pairwise orthogonal. One marked prime then gives a complete cubic character sum, while three additive differences remove the other local factors. As consequences we obtain exponential decay of every fixed Gowers norm and of twisted averages on affine subspaces of small codimension.
\end{abstract}
\maketitle

\section{Introduction and main results}
\label{sec:intro}
The Chowla conjecture predicts that products of shifted values of the M\"obius function have mean zero. Over the polynomial ring $\Fq[T]$ one can let the degree $n$ stay fixed while $q$ grows~\cite{CarmonRudnick2014,Carmon2015}, or fix $q$ and let $n$ grow~\cite{SawinShusterman2022}. We work in the second regime when $q$ is a power of $2$. Our main result saves a fixed power of $q^n$ for every number $k$ of shifts, with a degree threshold that depends only on $k$, so that the same threshold serves all fields of characteristic two, all pairwise distinct shifts of degree less than $n$, and every additive twist. The same statement holds for the Liouville function.

Put $K=\Fq$, where $q$ is a power of $2$, and write $\V_n=\{x\in K[T]:\deg x<n\}$ and $\M_n=T^n+\V_n$. A prime will always mean a monic irreducible polynomial. On nonzero monic polynomials let $\lambda(F)=(-1)^{\Omega(F)}$, with prime factors counted with multiplicity, and put $\mu(F)=\lambda(F)$ for squarefree $F$ and $\mu(F)=0$ otherwise. We take $\deg0=-\infty$. Throughout, $\E$ denotes the uniform average over the indicated finite set.

For $\nu\in\{\mu,\lambda\}$ and $\bfh=(h_1,\ldots,h_k)\in\V_n^k$ consider the function
\[
 \fg(x)=\prod_{i=1}^k\nu(T^n+x+h_i),\qquad x\in\V_n.
\]
Since $\V_n$ has exponent two, every additive character of $\V_n$ takes values in $\{1,-1\}$ and is therefore a Walsh character $x\mapsto(-1)^{\ell(x)}$ with $\ell:\V_n\to\Ftwo$ linear over $\Ftwo$. Our convention is $\widehat f(\chi)=\E_{x\in\V_n} f(x)\chi(x)$. Extending $\ell$ to $K[T]$ by ignoring coefficients of degree at least $n$ gives a character trivial on $T^n$. Conversely, restricting any character of $K[T]$ to $T^n+\V_n$ contributes at most the constant sign $\chi(T^n)$ in addition to the character of $\V_n$.

\begin{theorem}\label{thm:main}
For every integer $k\ge1$ there are $\delta_k>0$ and $n_0(k)$ such that, for every power $q$ of $2$, $n\ge n_0(k)$ and pairwise distinct $h_1,\ldots,h_k\in\V_n$,
\begin{equation}\label{eq:main}
 \max_{\chi\in\widehat{\V_n}}|\widehat{\fg}(\chi)|
 \le q^{-\delta_k n}\qquad(\nu=\mu,\lambda).
\end{equation}
In particular the trivial character gives the ordinary Chowla averages, with the shifts allowed to vary up to degree $n-1$.
\end{theorem}

We allow the shifts to depend on $n$ because the Gowers norm~\cite{Gowers2001} of a single correlation already leads to such shifts. When we expand the Gowers norm, each vertex of the cube translates the tuple $\bfh$ by an arbitrary element of $\V_n$, so even for a fixed tuple $\bfh$ we have to bound correlations whose shifts range over all of $\V_n$. A degree threshold that is independent of the shifts lets us do this for all vertices at once, and we give the cube and affine restriction arguments in Section~\ref{sec:apps}.

\begin{theorem}\label{thm:rates}
Under the shift hypotheses of Theorem~\ref{thm:main}, for $\nu=\mu$ the following exponents are admissible in~\eqref{eq:main}, with the threshold allowed to depend on the chosen exponent.
\[
\begin{array}{c|cccc}
 k&1&2&3&4\\ \hline
 \delta&0<\delta<1/74&0<\delta<1/4114&
 8.72\cdot10^{-6}&8.48\cdot10^{-7}
\end{array}
\]
For $k=1$ the same range holds for $\lambda$. For $\mu$ and $k=1,2$, put $\mathfrak d_1=74$ and $\mathfrak d_2=4114$. At the endpoint $\delta=1/\mathfrak d_k$ the right hand side of~\eqref{eq:main} may be replaced by $O_k(q^2n^{2k+1}q^{-n/\mathfrak d_k})$.
\end{theorem}

\begin{remark}[Distinct shifts]\label{rem:distinct}
Some distinctness hypothesis is necessary in Theorem~\ref{thm:main}. If $k=2$ and $h_1=h_2$, then $\fg(x)=\nu(T^n+x+h_1)^2$. For $\nu=\lambda$ this function is identically $1$, so the trivial character gives $\widehat{\fg}(\chi)=1$. For $\nu=\mu$ it is the indicator of squarefree polynomials, whose mean over $\M_n$ is $1-1/q$ for $n\ge2$. The same applies to the corollaries in Section~\ref{sec:apps}, which assume the hypotheses of Theorem~\ref{thm:main}.
\end{remark}

\subsection{Earlier work}
When $n$ is fixed and $q$ tends to infinity, Carmon and Rudnick~\cite{CarmonRudnick2014} proved the Chowla conjecture in odd characteristic, and Carmon~\cite{Carmon2015} treated characteristic two. Their bounds decay with $q$ and say nothing for a fixed field. For fixed $q$ of odd characteristic $p$, Sawin and Shusterman~\cite{SawinShusterman2022} obtained power savings in $q^n$ for $k$-point M\"obius correlations under the hypothesis $q>p^2k^2 e^2$. The logarithmically averaged two-point theorem of Klurman, Mangerel and Ter\"av\"ainen~\cite{KlurmanMangerelTeravainen2023LogChowla} applies to every fixed $q$, including characteristic two, and gives a qualitative bound for a fixed nonzero shift.

For a single value the problem is easier. Bienvenu and L\^e~\cite[Theorem~11, (38)]{BienvenuLe2019} obtain $O_{q,\varepsilon}(q^{-(1/4-\varepsilon)n})$ for one M\"obius value against a linear phase over every fixed $q$. By the argument at the end of Section~\ref{sec:lambda} we can transfer this bound to a single Liouville value. Their exponent is much better than the one-point entry of Theorem~\ref{thm:rates}, which only records what the present method gives.

Two recent preprints concern the fixed-field problem in characteristic two. Conn~\cite[Theorem~1.1]{Conn2026} proves a power saving for fixed distinct shifts of the M\"obius function when
\[
 q>4(2k)^{4k}/(2k-1)^{4k-2}.
\]
His method uses Berlekamp's discriminant~\cite{Berlekamp1976} to express the M\"obius sign on fourth-power fibres as an additive character and then estimates the resulting character sums by cohomological means; the same paper also proves a twin prime theorem in a large-field range. In his theorem the implied constant is chosen after the shifts, and the statement concerns the M\"obius function without an additive twist. Theorem~\ref{thm:main} removes the lower bound on $q$ and gives a threshold independent of the shifts.

For every fixed power $q$ of $2$, Wang, Du and Song~\cite[Theorems~1.1 and~1.2]{WDS2026} obtain a bound $O_{q,\bfh}((\log n)^2/n^2)$ for the M\"obius product with fixed distinct shifts, and $O_{\bfh}(1/n)$ for the Liouville product over $\Ftwo[T]$. In the decomposition $F=U^2+TD^2$ their absolute value is taken \emph{before} averaging over $D$, which permits arbitrary bounded weights in $D$. They also treat quadratic Boolean phases for $\mu$, and in~\cite[Theorem~1.4]{WDS2026} they give exponential bounds for certain even correlations on restricted cosets. In~\eqref{eq:main} the absolute value is taken \emph{after} summing over the entire monic layer, so Theorem~\ref{thm:main} does not imply their fibrewise statements. In return Theorem~\ref{thm:main} includes the linear phase, allows arbitrary distinct shifts below degree $n$, and gives exponential decay over every field of characteristic two. We use their local formula~\cite[Theorem~3.1]{WDS2026} as the starting point of the proof.

\subsection{Outline of the proof}
Write $F=U^2+TD^2$, so $F'=D^2$. The local formula of Wang, Du and Song~\cite[Theorem~3.1]{WDS2026} expresses $\mu(F)$ by factors at the primes of $D$ and a sign at infinity. We recall it in Proposition~\ref{prop:local}. At a simple prime $P$ of $D$ the factor is an additive character of a cubic expression in the odd coordinate of $U$, divided by a square root of $U$ modulo $P$. If we fix $D$ and the residue of $U$ modulo $P$, the odd coordinate of $U$ modulo $P$ can still vary. For a prime of degree $t$ the resulting complete cubic sum saves $q^{-t/2}$, up to a factor $2$, by Lemma~\ref{lem:complete}, a case of Weil's bound~\cite{Weil1948}, so to obtain exponential decay in $n$ from a single local factor we would like a prime of degree comparable to $n$. Here lies the main obstacle: there is no reason why a given $D$ should have such a factor, and even if one of the shifted polynomials has a suitable prime, the local factors from the other shifts can occupy the whole range of summation.

We address the first difficulty by varying the derivative itself. For each prime $\pi$ of a suitable degree $r$ we split
\[
 \pi(F+h_i)=U_i^2+T D_i^2 .
\]
The translation $F\mapsto F+\pi w^2$ fixes all $D_i$ and translates $U_i$ by $\pi w$, and we weight this family by the number $Y_\pi(F)$ of ways of marking one large prime in each $D_i$. The mean of the weight is small, but only of polynomial order in $n$. For another prime $\tau$ of degree $r$, translation by $\tau w^2$ fixes $Y_\tau$ while averaging $Y_\pi$ to its exact mean, so the centred weights are pairwise orthogonal. Since the number of multipliers is exponential in $r$, we may then divide by the mean at the cost of a polynomial factor (Lemma~\ref{lem:variance}).

For the second difficulty we keep only the first marked prime, say $P$, in the sum. On each coset of the multiples of a product of other local moduli, the denominator of each remaining local phase is fixed and the numerator is a cubic polynomial, so three additive differences annihilate the phase, as we show in~\eqref{eq:three}. We divide the remaining factors into groups and apply Cauchy--Schwarz three times for each group (Lemma~\ref{lem:remove}); the cubic term at $P$ survives because the difference directions are linearly independent modulo $P$ outside a small set (Proposition~\ref{prop:marked}). We also have to make it unlikely that the first mark divides another row. A prime common to two rows divides a fixed eliminant, which is nonzero once we exclude at most one multiplier per pair of shifts, even when the shifts have degree $n-1$, and Lemma~\ref{lem:bad} shows that such coincidences are rare. Section~\ref{sec:finite} solves the resulting system of degree inequalities with all parameters proportional to $n$. Apart from the $8^b$-th root in Lemma~\ref{lem:remove}, each step loses only a polynomial factor in $n$ or an exponentially small error, and it is this root that explains the size of the exponents in Theorem~\ref{thm:rates}.

For the Liouville function the square divisors of $F+h_i$ need not agree. After solving their congruences we must estimate products of $\mu(c_i^2F+z_i)$ with different $c_i$. The same argument applies if we prescribe different degrees for the marked primes, and we state the resulting estimate separately as Corollary~\ref{cor:slopes}. In Section~\ref{sec:lambda} we use it for ordinary correlations of $\lambda$ and then pass to the Walsh spectrum through a fourth moment.

The paper is organised as follows. Section~\ref{sec:local} recalls the local formula and proves the differencing lemma. Section~\ref{sec:target} treats the retained prime. Section~\ref{sec:axes} proves the second moment over multipliers. In Section~\ref{sec:finite} we bound the exceptional set, choose the parameters and prove the M\"obius parts of Theorems~\ref{thm:main} and~\ref{thm:rates}. Section~\ref{sec:lambda} treats the Liouville function and completes both proofs. Section~\ref{sec:apps} deduces the bounds for Gowers norms and affine subspaces, and Section~\ref{sec:formal} lists the corresponding Lean declarations.

\section{Local factors on an odd degree layer}
\label{sec:local}
Since every coefficient in $K$ has a unique square root, separating the even and odd powers of $T$ gives two additive maps
\[
 \mathsf A(L)=\sum_{i\ge0}\sqrt{[T^{2i}]L}\,T^i,\qquad
 \mathsf B(L)=\sum_{i\ge0}\sqrt{[T^{2i+1}]L}\,T^i .
\]
They satisfy $L=\mathsf A(L)^2+T\mathsf B(L)^2$, $\mathsf B(L)^2=L'$ and
\begin{equation}\label{eq:squaremult}
 \mathsf A(c^2L)=c\mathsf A(L),\qquad \mathsf B(c^2L)=c\mathsf B(L).
\end{equation}
We apply this splitting twice: the first split keeps the derivative fixed during summation, and the second gives the two coordinates of the local character, which we vary separately.

For a prime $P$ let $E_P=K[T]/(P)$, denote reduction by a bar, and write $\psi_P(z)=(-1)^{\Tr_{E_P/\Ftwo}z}$. We use the \emph{single-polynomial} identity in the odd degree case of Wang, Du and Song~\cite[Theorem~3.1, (3.4)--(3.5)]{WDS2026}. In that identity the square root of the derivative is monic of degree $d\ge1$ and the even coordinate has degree at most $d$, with no condition on the differences of two shifts. The following formulation also includes the zero values.

\begin{proposition}[Odd degree trace formula]\label{prop:local}
Let $D\in\M_d$, $d\ge1$, and set $S(D)=\prod_{P^e\parallel D,\,e\ge2}P^e$. If $\deg U\le d$, then
\begin{equation}\label{eq:loc}
 \mu(U^2+TD^2)=\epsilon_D(U\bmod S(D)^2)\prod_{P\parallel D}g_{P,D}(U),
 \qquad |\epsilon_D|\le1 .
\end{equation}
For $P\parallel D$ put $d_P=\overline{\mathsf B(D)}\ne0$, $\sigma_P=\bar T^{1/4}$. Then
\begin{equation}\label{eq:cubic}
 g_{P,D}(U)=
 \begin{cases}
 0,&\bar U=0,\\
 \displaystyle\psi_P\left(\frac{(\overline{\mathsf B(U)}+\sigma_P d_P)^3}
 {d_P^2\sqrt{\bar U}}\right),&\bar U\ne0 .
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
First suppose $(U,D)=1$, so that $\deg(U^2+TD^2)=2d+1$. The theorem expresses the sign as a product of a constant depending only on $K,d$ and the finite local signs at $P^e\parallel D$. At each such prime power the finite sign on the coprime pairs is a function of $\mathsf A(U),\mathsf B(U)$ modulo $P^e$. If $U$ changes by a multiple of $S(D)^2$, both coordinates change by multiples of $S(D)$ by~\eqref{eq:squaremult}, and thus the constant and all factors with $e\ge2$ give a function $\epsilon_D$ of the stated residue class.

The derivative is $D^2$, so the polynomial fails to be squarefree precisely when some $P$ divides both $D$ and $U$ (see~\cite{LidlNiederreiter1997} for the derivative criterion). We define $\epsilon_D$ to be zero on the classes with $(U,S(D))\ne1$. Each remaining failure of coprimality is then detected by a simple prime, where~\eqref{eq:cubic} is zero. This proves the extension of the formula without restricting the range of $U$.

The cited theorem contains the simple-prime formula, but we derive the cube from its residue expression, because the derivation shows how the factor depends on both coordinates. Write $y=\overline{\mathsf B(U)}$, $z=\sqrt{\bar U}$, $\sigma=\sigma_P$ and $v=d_P$. The local differential before taking the absolute trace has the form
\[
 \left(\frac{T U'((U')^2+T(D')^2)}{U D^2}
       +\frac{T^3(D')^3}{U^2D}\right)dT .
\]
At a root of $P$ we take $D$ as local parameter, which is possible since $D'= \mathsf B(D)^2$ has value $v^2\ne0$. For the first summand we put $Z=T U'((U')^2+T(D')^2)/U$ and write its differential as $(Z/D')\,dD/D^2$. Its residue is the coefficient of $D$ in the power series of $Z/D'$ in this local parameter, and since $D''=0$ this coefficient is $Z'/(D')^2$ at the root. Using $U''=0$ as well gives
\[
 Z'=\frac{(U')^3}{U}
     +\frac{T(U')^2((U')^2+T(D')^2)}{U^2}.
\]
The simple-pole summand contributes $T^3(D')^2/U^2$. Substituting $\bar T=\sigma^4$, $\bar U=z^2$, $\overline{U'}=y^2$, $\overline{D'}=v^2$ gives the sum of the two residues
\[
 \frac{y^6}{v^4z^2}
 +\frac{\sigma^4 y^8}{v^4z^4}+\frac{\sigma^8y^4}{z^4}
 +\frac{\sigma^{12}v^4}{z^4}.
\]
Summing over the conjugate roots and taking the trace to $\Ftwo$ amounts to applying the absolute trace of $E_P$. Inside that trace we take square, fourth, fourth and fourth roots of the four terms, respectively, and the argument becomes
\[
 \frac{y^3}{v^2z}+\frac{\sigma y^2}{vz}+\frac{\sigma^2y}{z}+\frac{\sigma^3v}{z}
 =\frac{(y+\sigma v)^3}{v^2z}.
\]
This proves~\eqref{eq:cubic}, including the possible prime $P=T$ for which $\sigma=0$.
\end{proof}

\subsection{Three differences with a fixed denominator}
For a real function on a finite abelian group $\mathcal G$ let $\Delta_u f(x)=f(x+u)f(x)$ be the multiplicative derivative, as in~\cite{GreenTao2010}. These operators commute, and for a list $\mathbf u=(u_1,\ldots,u_j)$ their composition has the form
\begin{equation}\label{eq:directions}
 \Delta_{\mathbf u}f(x)
 =\prod_{\omega\in\{0,1\}^j}f\left(x+\sum_{i=1}^j\omega_iu_i\right).
\end{equation}
The identity follows by induction, since the last direction produces two translates of the preceding product. It counts vertices with their multiplicities even when two of them coincide.

Fix $P\parallel D$. On $\V_l$ put $U(x)=U_0+cx$, and let $\mathcal H$ be an additive subgroup such that $P\mid cu$ for all $u\in \mathcal H$. The class of $U$ modulo $P$ is then constant on each coset of $\mathcal H$, and we write $g_{P,D}(U(x))=\Phi(x)\phi(x)$, where $\Phi=1_{\bar U\ne0}$ and $\phi$ agrees with $g_{P,D}$ off the poles and is $1$ on them. Then
\begin{equation}\label{eq:three}
 \Delta_{u_1}\Delta_{u_2}\Delta_{u_3}\phi=1
 \qquad (u_1,u_2,u_3\in \mathcal H).
\end{equation}
To compute the differences, we take a representative $x_0$ of a coset on which $\overline{U(x_0)}\ne0$ and write
\[
 \gamma=\big(d_P^2\sqrt{\overline{U(x_0)}}\big)^{-1},\qquad
 z=\overline{\mathsf B(U(x))}+\sigma_P d_P,\qquad
 v_u=\overline{\mathsf B(cu)}\quad(u\in \mathcal H).
\]
Here $\gamma$ is constant on the coset, and translation by $u$ takes $z$ to $z+v_u$. The two terms in the first difference of $\psi_P(\gamma z^3)$ combine inside the trace, and before taking the trace the successive sums are
\begin{align*}
 \gamma\big((z+v_1)^3+z^3\big)
   &= \gamma(v_1 z^2+v_1^2z+v_1^3),\\
 \gamma\big(v_1((z+v_2)^2+z^2)+v_1^2v_2\big)
   &= \gamma(v_1v_2^2+v_1^2v_2).
\end{align*}
Here $v_j=v_{u_j}$. The second line is independent of $x$, so its next difference is zero inside the trace. On a pole coset the extended sign is already constant, and~\eqref{eq:three} holds on all cosets. The original local factor also contains $\Phi$, whose third multiplicative difference would be $\Phi$ itself, and we remove it at the first application of Cauchy--Schwarz.

\begin{lemma}\label{lem:remove}
Let $\mathcal H_1,\ldots,\mathcal H_b\le \mathcal G$. Suppose $\Phi_j:\mathcal G\to[-1,1]$ is invariant under $\mathcal H_j$ and $\phi_j:\mathcal G\to\{\pm1\}$ satisfies~\eqref{eq:three} for $\mathcal H_j$. Choose three independent uniform directions in each $\mathcal H_j$, all choices independent, and concatenate them into $\mathbf u$. Then for every real $f$ on $\mathcal G$,
\begin{equation}\label{eq:remove}
 \left|\E_x f(x)\prod_{j=1}^b \Phi_j(x)\phi_j(x)\right|^{8^b}
 \le \E_{\mathbf u}\left|\E_x\Delta_{\mathbf u} f(x)\right|.
\end{equation}
\end{lemma}
\begin{proof}
For $\Phi$ invariant under $\mathcal H$, $|\Phi|\le1$, Cauchy--Schwarz on the cosets gives
\[
 \left|\E_x \Phi(x)g(x)\right|^2
 =\left|\E_x \Phi(x)\E_{u\in \mathcal H}g(x+u)\right|^2
 \le \E_x|\E_{u\in \mathcal H}g(x+u)|^2
 =\E_{u\in \mathcal H}\E_x\Delta_u g(x).
\]
For the last equality we expand the square using two independent uniform elements $y_1,y_2\in \mathcal H$. The substitution $(x,y_1,y_2)\mapsto(x+y_1,y_1,y_2-y_1)$ is a bijection of $\mathcal G\times \mathcal H\times \mathcal H$ that leaves one variable unused. In particular the mean on the right is nonnegative, even though the summands may have either sign.

Denote the initial absolute mean by $L$. Jensen's inequality followed by the same estimate with $\Phi=1$ gives
\[
 L^4\le \E_{u_1\in \mathcal H}|\E_x\Delta_{u_1}g(x)|^2
     \le \E_{u_1,u_2\in \mathcal H}\E_x\Delta_{u_2}\Delta_{u_1}g(x).
\]
Repeating this once gives $L^8\le\E_{u_1,u_2,u_3\in \mathcal H}\E_x\Delta_{u_3}\Delta_{u_2}\Delta_{u_1}g(x)$. We apply the three estimates with $\mathcal H=\mathcal H_1$ and $g=\phi_1 f\prod_{j>1} \Phi_j\phi_j$. The factor $\Phi_1$ disappears at the first squaring, while the three differences of $\phi_1$ give $1$.

For fixed earlier directions $\mathbf v$ the remaining factors are $\Delta_{\mathbf v}\Phi_j$, a product of translates of an $\mathcal H_j$-invariant function bounded by $1$, and $\Delta_{\mathbf v}\phi_j$, which still satisfies~\eqref{eq:three} because the differences commute. Thus if $L_0$ denotes the original left hand mean in~\eqref{eq:remove}, the induction after $i$ groups reads
\[
 |L_0|^{8^i}\le \E_{\mathbf v}\left|\E_x
      \Delta_{\mathbf v}\Big(f\prod_{j>i}\Phi_j\phi_j\Big)(x)\right|.
\]
Raising to the eighth power and moving that power inside the average over $\mathbf v$ gives the next step. Taking $i=b$ proves the lemma.
\end{proof}

\section{The prime retained in the sum}
\label{sec:target}
At a prime $P$ of degree $t$, the two quantities $\sqrt{\bar U}$ and $\overline{\mathsf B(U)}$ enter~\eqref{eq:cubic} differently, so we first fix the former and complete the sum in the latter. The next lemma is a special case of Weil's bound for exponential sums with polynomial arguments~\cite{Weil1948}; we include the short proof because it is elementary for cubic polynomials in characteristic two.

\begin{lemma}\label{lem:complete}
Let $E$ be a finite field of characteristic two, $\psi$ its absolute trace character, and $W\le E$ an $\Ftwo$-subspace. If $\zeta\notin W$ and $v\ne0$, then for arbitrary $a_w\in E$,
\begin{equation}\label{eq:complete}
 \left|\E_{z\in E}\prod_{w\in W}
       \psi\left(\frac{(z+a_w)^3}{v^2(\zeta+w)}\right)\right|
 \le 2|E|^{-1/2}.
\end{equation}
\end{lemma}
\begin{proof}
When we write the product of characters as one character of a sum, the coefficient of $z^3$ does not involve any $a_w$. To compute it, we use the subspace polynomial $L_W(X)=\prod_{w\in W}(X+w)$, which is additive by a theorem of Ore~\cite{Ore1933} (see also~\cite{LidlNiederreiter1997}). For completeness we recall the induction: $L_{\{0\}}=X$, and if $e\notin W$ then
\[
 L_{W+\Ftwo e}(X)=L_W(X)L_W(X+e)
                 =L_W(X)^2+L_W(e)L_W(X)
\]
whenever $L_W$ is additive. The same induction shows that $L'_W$ is constant, and evaluating the derivative at zero gives $\prod_{0\ne w\in W}w\ne0$. Taking the logarithmic derivative away from the roots, we find the cubic coefficient
\[
 p_3=v^{-2}\sum_{w\in W}\frac1{\zeta+w}
   =v^{-2}\frac{L'_W(\zeta)}{L_W(\zeta)}\ne0 .
\]
Write the resulting polynomial as $p(z)=p_3z^3+p_2z^2+p_1z+p_0$. To estimate the complete sum, set the two variables of its square equal to $z+u$ and $z$. Then
\[
 \left(\sum_{z\in E}\psi(p(z))\right)^2
 =\sum_{u\in E}\psi(p_3u^3+p_2u^2+p_1u)
     \sum_{z\in E}\psi(p_3uz^2+p_3u^2z).
\]
The coefficients $p_2,p_1$ enter only the outer sign, while invariance of the trace under squaring gives
\[
 \sum_z\psi(p_3uz^2+p_3u^2z)=
 \sum_z\psi\big((\sqrt{p_3u}+p_3u^2)z\big).
\]
Since the absolute trace is a nonzero linear form~\cite{LidlNiederreiter1997}, the linear sum vanishes unless $\sqrt{p_3u}=p_3u^2$. Squaring gives $p_3u=p_3^2u^4$, whence either $u=0$ or $p_3u^3=1$. There are at most four such $u$, so the squared sum is at most $4|E|$, and dividing by $|E|^2$ proves~\eqref{eq:complete}.
\end{proof}

\begin{lemma}\label{lem:target}
Let $P\parallel D$ have degree $t$, $P\nmid c$, and $l\ge2t$. Put $g(x)=g_{P,D}(U_0+cx)$ on $\V_l$. For directions $u_1,\ldots,u_j\in\V_l$ such that the elements $\sqrt{\overline{cu_i}}$ of $E_P$ are linearly independent over $\Ftwo$,
\[
 \left|\E_{x\in\V_l}\Delta_{\mathbf u}g(x)\right|\le2q^{-t/2}.
\]
\end{lemma}
\begin{proof}
Every $x\in\V_l$ is uniquely $x_0+Py$ with $x_0\in\V_t$ and $y\in\V_{l-t}$. We fix $x_0$ and, for $\omega\in\Ftwo^j$, put
\[
 u_\omega=\sum_i\omega_i u_i,\qquad
 w_\omega=\sqrt{\overline{cu_\omega}},\qquad
 \zeta=\sqrt{\overline{U_0+cx_0}}.
\]
The square root on $E_P$ is additive, so by the linear independence of the increments the map $\omega\mapsto w_\omega$ is a bijection onto their binary span $W$. In~\eqref{eq:directions} the pole coordinates are therefore exactly $\zeta+w_\omega$, each once, and if $\zeta\in W$, one of the factors vanishes for \emph{every} $y$ in this class.

Otherwise use the unique $\omega$ corresponding to each $w$ to set
\[
 a_{w_\omega}=\overline{\mathsf B(U_0+c(x_0+u_\omega))}
                  +\sigma_Pd_P,\qquad z=\overline{\mathsf B(cPy)}.
\]
Additivity of $\mathsf B$ shows that the numerators in~\eqref{eq:cubic} are $(z+a_{w_\omega})^3$, and the product rule gives
\[
 z^2=\overline{(cPy)'}=\bar c\,\overline{P'}\,\bar y
\]
with $\bar c\,\overline{P'}\ne0$. Since $l\ge2t$, each element of $E_P$ has $q^{l-2t}$ representatives $y\in\V_{l-t}$, and this count is preserved when we multiply by the displayed nonzero coefficient and take a square root. Thus the conditional average over $y$ is exactly the complete mean of Lemma~\ref{lem:complete}, and averaging its absolute bound over $x_0$ gives the assertion.
\end{proof}

\subsection{A product with one prime marked in each row}
The passage to $\lambda$ will involve different slopes and primes of different degrees. We therefore allow $b=k+1$ groups of factors in general, and only $b=b_k$ groups when all slopes coincide and the marked primes have a common degree, where $b_1=1$ and $b_k=k+1$ for $k\ge2$.

\begin{proposition}\label{prop:marked}
Let $D_i$ be monic of degrees at most $d+\beta$, and let $P_i\parallel D_i$ be distinct primes of degrees $t_i\ge t=t_1$. Suppose $P=P_1$ divides none of $D_2,\ldots,D_k$, and $P\nmid c_1$. If
\begin{equation}\label{eq:width}
 l\ge2t,\qquad 1\le J\le t,\qquad
 \max\Big\{d+\beta-t,\sum_{i=2}^k t_i\Big\}+J\le l ,
\end{equation}
then for any $U_i,c_i\in K[T]$ subject to the above conditions and any Walsh character $\chi$ of $\V_l$,
\begin{align}
 &\left|\E_{x\in\V_l}\chi(x)
    \prod_{i=1}^k\prod_{Q\parallel D_i}g_{Q,D_i}(U_i+c_ix)\right|\le \mathcal E_b(t,J),\label{eq:marked}\\
 &\mathcal E_b(t,J)=
 \left(2q^{-t/2}+(2^{3b}-1)q^{-J}\right)^{1/8^{b}}.\notag
\end{align}
\end{proposition}
\begin{proof}
Only the factor at $P_1$ in the first row will be left in the sum. In row $i$ we put all simple primes other than $P_i$ into one group, with modulus $M_i$, and for $b=k+1$ we put the remaining marked primes into a final group with modulus $M_*$. The degree bounds are
\[
 M_i=\prod_{\substack{Q\parallel D_i\\Q\ne P_i}}Q,\qquad
 \deg M_i\le d+\beta-t_i\le d+\beta-t,\qquad
 M_*=\prod_{i=2}^kP_i,\qquad \deg M_*=\sum_{i=2}^k t_i .
\]
For $k=1$ the last group is empty and can be omitted. The hypothesis on $P_1$ ensures that every modulus, including $M_i$ for $i>1$, is coprime to $P_1$. The moduli need not be pairwise coprime, and if a prime occurs in two rows, we retain its factor in each row with the corresponding argument.

For each modulus $M$ we take the subgroup $\mathcal H_M=M\V_{l-\deg M}$ of polynomials in $\V_l$ divisible by $M$. Since $Q\mid u$ implies $Q\mid c_i u$, Section~\ref{sec:local} applies to the whole group of factors, even if $c_i$ is divisible by $Q$. Their indicators multiply to an $\mathcal H_M$-invariant function and their extended signs satisfy~\eqref{eq:three} after multiplication, while a Walsh character has constant first difference and second difference $1$. Applying Lemma~\ref{lem:remove} therefore gives, for the absolute mean $L$ in~\eqref{eq:marked},
\[
 L^{8^b}\le \E_{\mathbf u}
       \left|\E_{x\in\V_l}\Delta_{\mathbf u}g(x)\right|,\qquad
 g(x)=g_{P,D_1}(U_1+c_1x),
\]
where $\mathbf u$ consists of $3b$ independent choices, three from each subgroup. For a uniform direction $u\in \mathcal H_M$ each value in the image of $u\mapsto\sqrt{\overline{c_1u}}$ occurs with probability
\[
 q^{-\min(t,l-\deg M)}\le q^{-J}.
\]
Indeed, $u=My$ with $y$ uniform on $\V_{l-\deg M}$. Reduction of this space modulo $P$ is injective when $l-\deg M\le t$ and surjective with equal fibres otherwise, while multiplication by $\overline{c_1M}$ and the square root are bijective. The bound follows from~\eqref{eq:width}.

Now we fix a nonempty subset of the $3b$ positions and all the directions except one in this subset. A zero sum of the corresponding increments prescribes a single value of the missing increment, which has probability at most $q^{-J}$, so a union bound over the $2^{3b}-1$ nonempty subsets bounds the probability of linear dependence. On this event the inner absolute mean is at most $1$, and on the complement Lemma~\ref{lem:target} gives $2q^{-t/2}$. After taking the $8^b$-th root, the two contributions give exactly the upper bound in~\eqref{eq:marked}.
\end{proof}

\section{A second moment over irreducible multipliers}
\label{sec:axes}
\subsection{Projection onto the odd coordinate}
We now return to the average over $\M_n$. To include the congruences that will arise from square divisors, we let $\beta\ge0$ be an integer and $c_i$ be monic of degree $\deg c_i\le \beta$, and we call each of the following $k$ expressions a row, imposing the indicated conditions on the offsets $z_i\in K[T]$.
\begin{equation}\label{eq:rows}
 G_i(F)=c_i^2F+z_i,\qquad \deg z_i<n+2\deg c_i,\qquad
 L_{ij}=c_j^2 z_i+c_i^2 z_j\ne0\quad(i\ne j).
\end{equation}
The case $\beta=0$ is the original M\"obius problem, and the condition on $L_{ij}$ says that the rational shifts $z_i/c_i^2$ are distinct. For an additive character $\chi$ on $K[T]$ put
\[
 f(F)=\chi(F)\prod_i\mu(G_i(F)),\qquad F\in\M_n .
\]

Choose integers $r,d,m,t$ and mark degrees $t_i$ with $t_1=t\le t_i$. For $\beta=0$ we use $b=b_k$ groups with marks of one degree $t_i=t$, whereas for $\beta>0$ we take $b=k+1$ and choose pairwise distinct $t_i>2r$. In both cases suppose
\begin{equation}\label{eq:par}
 n+r=2d+1,\quad d+m=n,\quad \beta<r<t,\quad r\le d,
 \quad \sum_i t_i\le\min(d,m).
\end{equation}
For a prime $\pi$ of degree $r$ write $D_\pi(F)=\mathsf B(\pi F)$, where $\mathsf B(\cdot)$ denotes the odd split coordinate from Section~\ref{sec:local}. Thus $D_\pi(F)^2=(\pi F)'$, and the polynomials
\begin{equation}\label{eq:projection}
 D_i=D_\pi(G_i(F))=c_iD_\pi(F)+D_\pi(z_i)
\end{equation}
are monic of degrees $d+\deg c_i$, since $\pi G_i(F)$ is monic of degree $2(d+\deg c_i)+1$. The strict inequality on $\deg z_i$ gives $\deg(\pi z_i)\le 2(d+\deg c_i)$, whence $\deg D_\pi(z_i)<d+\deg c_i$. Thus $D_\pi(z_i)$ may have degree $d+\deg c_i-1$ without changing the leading term.

From~\eqref{eq:par} we have $r+2m=n+1$, so $\deg(\pi w^2)\le n-1$ for $w\in\V_m$ and $F\mapsto F+\pi w^2$ permutes $\M_n$. Each $D_i$ is invariant under this translation because the increment in $\pi G_i$ is a square, whereas a translation by a second multiplier varies the $D_i$ in a controlled way.

\begin{lemma}\label{lem:projection}
For uniform $F\in\M_n$, $D_\pi(F)$ is uniform on $\M_d$. If $\tau\ne\pi$ is another prime of degree $r$, then
\[
 D_\pi(F+\tau w^2)=D_\pi(F)+D_\pi(\tau)w,\qquad
 D_\tau(F+\tau w^2)=D_\tau(F),
\]
where $D_\pi(\tau)$ is nonzero and has degree less than $r$.
\end{lemma}
\begin{proof}
If $x\in\V_n$, then $\deg(\pi x)\le2d$ and so $D_\pi(x)\in\V_d$. If $x$ belongs to the kernel then $\pi x=y^2$ for some $y$, so primality implies $\pi\mid y$ and hence $x=\pi w^2$. For $w\ne0$ the condition $r+2\deg w<n$ is equivalent to $\deg w<m$, so the kernel is in bijection with $\V_m$ and has size $q^m$. Hence the image of $\V_n$ has size $q^{n-m}=q^d$ and fills $\V_d$, and every element of $\V_d$ has exactly $q^m$ preimages. Since $D_\pi(T^n)$ is monic of degree $d$ and $D_\pi(T^n+x)=D_\pi(T^n)+D_\pi(x)$, it follows that $D_\pi(F)$ is uniform on $\M_d$ for uniform $F\in\M_n$.

For the second assertion use~\eqref{eq:squaremult} on $\pi\tau w^2$ and $\tau^2 w^2$. The polynomial $\pi\tau$ is squarefree and has positive even degree $2r$, so it is not a square and its odd coordinate has degree at most $r-1$.
\end{proof}

\subsection{Eliminating exceptional multipliers}
The variables $D_i$ in~\eqref{eq:projection} are all functions of the same $D_\pi(F)$, and to isolate one marked prime it is enough to arrange that their pairwise eliminants are nonzero. Indeed, multiplying~\eqref{eq:projection} for $i$ and $j$ by $c_j$ and $c_i$ respectively and adding eliminates $F$ and gives
\begin{equation}\label{eq:eliminate}
 c_jD_i+c_iD_j=c_jD_\pi(z_i)+c_iD_\pi(z_j)=D_\pi(L_{ij}).
\end{equation}
Let $\calP_j$ be the primes of degree $j$ and $I_j=|\calP_j|$. We restrict the multipliers to
\[
 \base=\{\pi\in\calP_r:D_\pi(L_{ij})\ne0\ \forall\,i<j\}.
\]
For fixed $i<j$, vanishing of $D_\pi(L_{ij})$ would make $\pi L_{ij}$ a square, and then $\pi$ would have to be the unique prime of odd valuation in $L_{ij}$. As $L_{ij}$ is nonzero, each pair excludes at most one prime, independently of the sizes of the shifts, and thus
\[
 |\base|\ge I_r-\binom{k}{2}.
\]
We assume henceforth $r,t\ge4$, $I_r\ge2\binom{k}{2}+2$ and $I_t\ge2k$, so that in particular $|\base|\ge2$. These conditions hold uniformly for large $r,t$, since the factorisation of $X^{q^j}-X$ over $K$ gives the standard prime polynomial count (see~\cite{Rosen2002})
\begin{equation}\label{eq:primecount}
 q^j=\sum_{e\mid j}eI_e,\qquad
 jI_j\ge q^j-\sum_{1\le e\le j/2}q^e\ge q^j/2\quad(j\ge4).
\end{equation}
Here the last sum is at most $2q^{\lfloor j/2\rfloor}$ and $q\ge2$. We also obtain $|\base|\ge q^r/(4r)$.

\subsection{Counting marks on two fibres}
For the degree pattern fixed above, let $\mathcal T$ be the set of ordered tuples $\mathbf P=(P_1,\ldots,P_k)$ with $P_i\in\calP_{t_i}$ and $P_i$ pairwise distinct. Distinctness allows us to solve the congruences within one tuple by the Chinese remainder theorem. It is automatic when the degrees differ, but when all degrees equal $t$ we must exclude repetitions even if several $D_i$ share a prime.
\begin{lemma}\label{lem:variance}
For $\pi\in\base$ let $Y_\pi(F)$ count the ordered tuples of distinct $P_i\in\calP_{t_i}$ such that $P_i\mid D_i$ for all $i$. Put
\[
 \rho=\begin{cases}
 q^{-kt}\prod_{i=0}^{k-1}(I_t-i),& \beta=0,\\
 \prod_{i=1}^k q^{-t_i}I_{t_i},&\beta>0,
 \end{cases}\qquad
 Y_{\max}=\begin{cases}
 \lfloor d/t\rfloor^k,&\beta=0,\\
 (d+\beta)^k,&\beta>0 .
 \end{cases}
\]
Then $\E_F Y_\pi=\rho$, and $\E_F Y_\pi Y_\tau=\rho^2$ for distinct $\pi,\tau\in\base$. For any $|f|\le1$ on $\M_n$,
\begin{equation}\label{eq:variance}
 |\E_F f(F)|\le
 \rho^{-1}\max_{\pi\in\base}|\E_F Y_\pi(F) f(F)|
 +\frac{Y_{\max}}{\rho\sqrt{|\base|}} .
\end{equation}
\end{lemma}
\begin{proof}
We compare two multipliers through a translation that sees only one of them. Translation by $\tau w^2$ leaves every $D_\tau$ fixed, so $Y_\tau$ is constant along it, while the same translation moves each $D_\pi(G_i(F))$ along a line on which the marks for $\pi$ are equidistributed. We first make this precise for a single tuple, writing
\[
 Y_{\pi,\mathbf P}(F)=\prod_i 1_{P_i\mid D_\pi(G_i(F))},
 \qquad Y_\pi(F)=\sum_{\mathbf P\in\mathcal T}Y_{\pi,\mathbf P}(F)
\]
for $\mathbf P\in\mathcal T$. Fix two different $\pi,\tau\in\base$ and an arbitrary $F$. By Lemma~\ref{lem:projection}, $Y_{\pi,\mathbf P}(F+\tau w^2)=1$ if and only if
\[
 c_iD_\pi(\tau) w\equiv-D_\pi(G_i(F))\pmod{P_i}
 \qquad(1\le i\le k).
\]
Both $c_i$ and $D_\pi(\tau)$ are nonzero of degree less than $t_i$, so their product is a unit modulo $P_i$ and each congruence prescribes one class of $w$ modulo $P_i$. Since the $P_i$ are distinct, the Chinese remainder theorem combines these congruences into one class modulo $P_1\cdots P_k$, a polynomial of degree $|\mathbf t|=\sum_i t_i$, and every class has exactly $q^{m-|\mathbf t|}$ representatives in $\V_m$, including when $m=|\mathbf t|$. Summing over $\mathbf P\in\mathcal T$, we obtain
\begin{equation}\label{eq:conditional}
 \E_{w\in\V_m}Y_\pi(F+\tau w^2)
 =q^{-|\mathbf t|}|\mathcal T|=\rho .
\end{equation}
The last equality is a count of tuples: for $\beta=0$ the size of $\mathcal T$ is the falling product $I_t(I_t-1)\cdots(I_t-k+1)$, and for $\beta>0$ it is $\prod_i I_{t_i}$, since the degrees are distinct. These are the two normalisations in the statement.

Averaging~\eqref{eq:conditional} over $F$ and using that translation by $\tau w^2$ permutes $\M_n$, we obtain the first moment. For the mixed moment we use the same translation once more; by Lemma~\ref{lem:projection} it fixes $Y_\tau$ pointwise, so
\begin{align*}
 \E_F Y_\pi(F)Y_\tau(F)
 &=\E_F\E_w Y_\pi(F+\tau w^2)Y_\tau(F+\tau w^2)\\
 &=\E_F Y_\tau(F)\E_wY_\pi(F+\tau w^2)
 =\rho^2 .
\end{align*}
We never applied the Chinese remainder theorem to two tuples at once, so a prime marked in the $\pi$ tuple may also occur in the $\tau$ tuple, and we need no joint independence of the family $(Y_\pi)$.

It remains to pass from the moments to~\eqref{eq:variance}. For $\beta=0$ each $D_i$ has at most $\lfloor d/t\rfloor$ distinct factors of degree $t$, and for unequal degrees it suffices to note that $D_i$ has at most $d+\beta$ prime factors of any given degree. Thus $0\le Y_\pi\le Y_{\max}$. When we expand the square below, the terms with $\pi\ne\tau$ vanish by the two moment identities and each diagonal term is at most $Y_{\max}^2$, which gives
\[
 \E_F\left|\E_{\pi\in\base}(Y_\pi-\rho)\right|^2
 =|\base|^{-2}\sum_{\pi\in\base}\E_F(Y_\pi-\rho)^2
 \le Y_{\max}^2/|\base| .
\]
Finally we use the exact identity
\[
 \rho\,\E_F f(F)=\E_{\pi\in\base}\E_F Y_\pi(F)f(F)
       -\E_F f(F)\left(\E_{\pi\in\base}(Y_\pi(F)-\rho)\right)
\]
The first term is at most $\max_{\pi\in\base}|\E_F Y_\pi(F)f(F)|$ in absolute value, and since $|f|\le1$, Cauchy--Schwarz and the previous display bound the second term by $Y_{\max}/\sqrt{|\base|}$. Dividing by $\rho>0$ gives~\eqref{eq:variance}.
\end{proof}

\begin{remark}[The cost of the weights]\label{rem:weights}
Lemma~\ref{lem:variance} uses only $|f|\le1$, so it applies to any bounded function on $\M_n$, and its cost is the factor $Y_{\max}/\rho$. For the parameters of Section~\ref{sec:finite} this factor is $O_k(n^{2k})$, as we show in the proof of Proposition~\ref{prop:finite}, and the last term in~\eqref{eq:variance} is exponentially small, since $|\base|\ge q^r/(4r)$ and $r$ will be proportional to $n$. Thus the reduction to a single multiplier loses only a polynomial factor in $n$.
\end{remark}

\section{The weighted estimate and the choice of parameters}
\label{sec:finite}
\subsection{The squarefull part and common primes}
By Lemma~\ref{lem:variance} we need only control a weighted average for each $\pi\in\base$. When $Y_\pi(F)>0$ we can choose a mark in every row, but we must still arrange that the marked factors are simple, that the first mark occurs in only one row, and that multiplication by $\pi$ changes every M\"obius sign predictably; a bound on the squarefull part will also control the cost of fixing the factors $\epsilon_D$ in~\eqref{eq:loc}. All probabilities in the next lemma concern just one multiplier.

\begin{lemma}\label{lem:bad}
Under~\eqref{eq:rows} and~\eqref{eq:par}, fix $\pi\in\base$ and an integer $1\le H,\ H+2\beta<t$. Outside a set of $F\in\M_n$ of proportion
\begin{equation}\label{eq:bad}
 \ll_k q^{-H/2}+\beta q^{-(d-\beta)/2}+q^{-r}+\frac{n+r+4\beta}{t}q^{-t},
\end{equation}
all $\deg S(D_i)\le H+2\beta$, no $D_i$ is divisible by $\pi$, and no degree $t$ prime of $D_1$ divides any $D_i$ with $i>1$.
\end{lemma}
\begin{proof}
Write $D_i=cX+v$ with $X=D_\pi(F)$ uniform on $\M_d$, $c=c_i$ and $v=D_\pi(z_i)$, so that $\deg v<d+\deg c$. We take out the monic common factor $Z=(c,v)$ and write $D_i=ZW$ with $W=\tilde cX+\tilde v$ and $(\tilde c,\tilde v)=1$. Prime by prime,
\[
 \deg S(ZW)\le 2\deg Z+\deg S(W).
\]
Indeed, at a prime $P$ the excess of the multiplicity in $S(ZW)$ over that in $S(W)$ is zero if $v_P(Z)=0$, and otherwise at most $v_P(Z)+1\le2v_P(Z)$, the additional unit being possible only if $v_P(W)=1$. Since $\deg Z\le \beta$, the event $\deg S(D_i)>H+2\beta$ forces $\deg S(W)>H$. This removal of $Z$ matters when the offset and slope share factors of large degree.

Every monic squarefull polynomial is the product of a square of degree $2e_1$ and the cube of a squarefree polynomial of degree $e_2$, so there are at most $q^{e_1+e_2}$ of each such shape. A divisor of $W$ is coprime to $\tilde c$, so a prescribed divisor of degree $j$ puts $X$ in one residue class. For $H<j\le d$ the probability is $q^{-j}$, and summing over $e_1,e_2$ costs at most
\[
 \sum_{\substack{e_1,e_2\ge0\\2e_1+3e_2>H}}q^{-e_1-2e_2}
 \le 2 q^{-H/2}\sum_{e_2\ge0}q^{-e_2/2}.
\]
For the inequality we hold $e_2$ fixed and sum the geometric progression over $e_1>(H-3e_2)/2$. If the lower limit is negative, summing from $e_1=0$ only improves the displayed upper bound.

There remains the range $d<j\le\deg W=d+\deg\tilde c\le d+\beta$. The congruence modulo such a divisor has at most one solution $X\in\M_d$, since the difference of two such solutions has degree less than $d$, and the number of divisors to test at degree $j$ is at most
\[
 \sum_{2e_1+3e_2=j}q^{e_1+e_2}
 \le q^{j/2}\sum_{e_2\ge0}q^{-e_2/2}\ll q^{j/2}.
\]
Dividing by $q^d$ and summing over at most $\beta$ degrees gives $O(\beta q^{-(d-\beta)/2})$. The constants in both geometric sums are absolute because $q\ge2$; in particular, passing to the dilated rows has not introduced an exponential factor depending on $\beta$ in the first tail term.

Finally, if $Q$ is any prime with $\deg Q\in\{r,t\}$, then $\beta<\deg Q\le d$. Thus $c_i$ is a unit modulo $Q$, and $Q\mid D_i$ prescribes one class of $X$ modulo $Q$, to which exactly $q^{d-\deg Q}$ polynomials of $\M_d$ belong. Taking $Q=\pi$ gives the second exceptional event with probability $q^{-r}$ in each row.

If $Q$ is a degree $t$ prime common to $D_1$ and $D_i$ with $i>1$, then by~\eqref{eq:eliminate} it divides $D_\pi(L_{1i})$, which is independent of $F$ and nonzero. Since $\deg L_{1i}<n+4\beta$, its odd coordinate after multiplication by $\pi$ has degree at most $n+r+4\beta$, so there are at most $(n+r+4\beta)/t$ candidates for $Q$, and for each of them the one condition $Q\mid D_1$ already costs $q^{-t}$. Summing the preceding bounds over the rows proves~\eqref{eq:bad}.
\end{proof}
\subsection{The estimate before optimisation}
Each row contributes at most twice its squarefull degree to the modulus on which we fix the non-simple factors. After this restriction at least $2t$ coefficients must remain for Lemma~\ref{lem:target} and at least $J$ coefficients must remain in each differencing subgroup, and these two requirements give the following pair of inequalities.

\begin{proposition}\label{prop:finite}
With $b$ and the mark degrees $t_i$ chosen as specified immediately before~\eqref{eq:par}, assume~\eqref{eq:rows}, \eqref{eq:par}, $r,t\ge4$, $I_r\ge2\binom{k}{2}+2$, $I_t\ge2k$, $1\le H,\ H+2\beta<t$, $1\le J\le t$. Put $R_0=2+2k(H+2\beta)$. If
\begin{equation}\label{eq:budget}
 2t+R_0\le m,\qquad d+\beta-t+J+R_0\le m ,
\end{equation}
and, for $\beta>0$, $\beta\le J<r$ and $H\le d-\beta$, then uniformly in the character and the rows,
\begin{align}
 |\E_F f(F)|&\ll_k n^{2k+1}q^{-\theta},\label{eq:finite}\\
  \theta&=\min\left\{\frac r2,\frac H2,
             \frac{t}{2\cdot8^{b}},\frac J{8^{b}}\right\}.\notag
\end{align}
\end{proposition}
\begin{proof}
As $Y_\pi$ is invariant under $F\mapsto F+\pi w^2$, we have
\begin{equation}\label{eq:weighted}
 \E_F Y_\pi(F) f(F)=\E_F Y_\pi(F)\E_{w\in\V_m} f(F+\pi w^2).
\end{equation}
We fix a nonexceptional $F$ with $Y_\pi(F)>0$ and choose a tuple counted by this weight. Since a repeated $P_i$ would force $\deg S(D_i)\ge2t>H+2\beta$, every chosen prime occurs simply in its own row. With $U_i=\mathsf A(\pi G_i(F))$, the identity
\begin{equation}\label{eq:odd}
 \pi G_i(F+\pi w^2)=(U_i+\pi c_i w)^2+T D_i^2
\end{equation}
places us on the odd degree layer $2(d+\deg c_i)+1$. In particular $\deg U_i\le d+\deg c_i$, and $\deg(\pi c_iw)\le r+\deg c_i+m-1=d+\deg c_i$. Differentiation of~\eqref{eq:odd} followed by reduction modulo $\pi$ gives
\[
 \pi' G_i(F+\pi w^2)\equiv D_i^2\not\equiv0\pmod\pi.
\]
Thus $G_i(F+\pi w^2)$ is coprime to $\pi$ for every $w$, and multiplicativity gives $\mu(G_i(F+\pi w^2))=-\mu(\pi G_i(F+\pi w^2))$, including zero values. We can therefore apply Proposition~\ref{prop:local} separately to all rows of~\eqref{eq:odd}.

Split $w=w_0+Rx$ by Euclidean division, with
\[
 R=T^2\prod_{i=1}^k S(D_i)^2,\qquad
 w_0\in\V_{\deg R},\quad x\in\V_l,\quad l=m-\deg R .
\]
The factor $T^2$ makes the local factor at $T$, when $T$ is a simple prime of some $D_i$, constant on each class, as in the formal proof. The argument below does not need this, since it treats a simple factor at $T$ like any other simple prime; the only effect of $T^2$ is the summand $2$ in $R_0$. The classes are equipotent and $\deg R\le R_0$. On the class $w_0$ write $U_i^*=U_i+\pi c_iw_0$ and $c_i^*=\pi c_iR$. The change $c_i^*x$ is divisible by $S(D_i)^2$, so the integrand of the inner mean in~\eqref{eq:weighted} is exactly
\begin{align*}
 &\Gamma(w_0)\chi(\pi R^2x^2)
       \prod_i\prod_{Q\parallel D_i}g_{Q,D_i}(U_i^*+c_i^*x),\\
 &\Gamma(w_0)=(-1)^k\chi(F+\pi w_0^2)\prod_i\epsilon_{D_i}(U_i^*\bmod S(D_i)^2).
\end{align*}
The leading factor has absolute value at most $1$, and a zero among the fixed factors annuls the entire class. The character of $x$ is additive since squaring is additive. Finally $P_1\nmid\pi c_1$ by degree, and $P_1$ divides neither $T$ nor any $S(D_i)$ because $t>1$ and $t>H+2\beta$, so $P_1\nmid c_1^*$; this last check ensures that fixing all the repeated-prime data has left the target coordinate free.

Since $\sum_{i=2}^k t_i\le d-t$ by~\eqref{eq:par}, the conditions~\eqref{eq:budget} imply~\eqref{eq:width}, and Proposition~\ref{prop:marked} bounds the inner average in~\eqref{eq:weighted} by $\mathcal E_b(t,J)$ in absolute value. On the exceptional set we use $|f|\le1$, and inserting Lemma~\ref{lem:bad} into~\eqref{eq:variance} yields
\[
 |\E_F f(F)|\ll_k\frac{Y_{\max}}{\rho}\left(
 \mathcal E_b(t,J)+q^{-H/2}+\beta q^{-(d-\beta)/2}+q^{-r}+
 \frac{n+r+4\beta}{t}q^{-t}+\sqrt r\,q^{-r/2}\right).
\]
To bound the prefactor in the case $\beta=0$, we use $I_t-i\ge I_t/2$ for $0\le i<k$ to obtain $\rho\ge(4t)^{-k}$ by~\eqref{eq:primecount}, and for $\beta>0$ we use $\rho\ge\prod_i(2t_i)^{-1}\ge(2n)^{-k}$; in both cases $Y_{\max}/\rho\ll_k n^{2k}$. Moreover
\[
 \mathcal E_b(t,J)\le (2+2^{3b})^{1/8^b}
       q^{-\min(t/2,J)/8^b}.
\]
The second squarefull tail, when present, is bounded by $\beta q^{-H/2}$ since $H\le d-\beta$, and the factors $\beta$, $\sqrt r$ and $(n+r+4\beta)/t$ are all $O(n)$. Comparing the remaining exponents with $\theta$ proves~\eqref{eq:finite}.
\end{proof}

\subsection{A common choice for square slopes}
We will need a form of the estimate in which the slopes and offsets can both depend on $n$, and the next corollary specifies their full range.

\begin{corollary}[Square slopes]\label{cor:slopes}
Let $k\ge1$, $C_k=1000(k+1)^2$. For every finite field $K=\Fq$ of characteristic two, let $c_1,\ldots,c_k$ be monic polynomials of degrees at most $n/C_k$, and suppose
\[
 \deg z_i<n+2\deg c_i,\qquad
 z_i/c_i^2\ne z_j/c_j^2\ \ (i\ne j).
\]
For every additive character $\chi$ of $K[T]$, with $f(F)=\chi(F)\prod_{i=1}^k\mu(c_i^2F+z_i)$, we have
\begin{equation}\label{eq:dilated}
 |\E_{F\in\M_n} f(F)|\le q^{-\eta_k n},\qquad
 \eta_k=\frac{1}{8C_k8^{k+1}}
 \qquad (n\ge n_1(k)).
\end{equation}
If all $c_i=1$, we may replace $\eta_k$ by $\alpha_k=1/(8C_k8^{b_k})$. In both estimates $n_1(k)$ is independent of $K$, the slopes, the offsets and the character.
\end{corollary}

\begin{proof}
Take $\beta=\max_i\deg c_i$ and $N=\lfloor n/C_k\rfloor$, so that $\beta\le N$. The following choices are integral and make $n+r$ odd.
\begin{equation}\label{eq:choice}
 r=2N+((n+1)\bmod 2),\qquad H=J=N,\qquad t=10(k+1)N .
\end{equation}
Set $d=(n+r-1)/2$, $m=(n-r+1)/2$, and choose the marks by
\[
 t_i=\begin{cases}
 t,&\beta=0,\\
 t+i-1,&\beta>0 .
 \end{cases}
\]
For sufficiently large $n$ in terms of $k$ alone we have $N\ge k$, and the prime supply in~\eqref{eq:primecount} suffices. The condition $t>2r$ follows from $r\le2N+1$; moreover $H+2\beta\le3N<t$, $H\le d-\beta$ and $\beta\le J<r$.

For the three width constraints observe that $m\ge n/2-N$, $m\le d$ and $R_0\le2+6kN$. The Chinese remainder condition and the target completion condition follow separately from
\begin{align*}
 \sum_i t_i &\le k(t+N)\le k(10k+11)N\le(C_k/2-1)N\le m,\\
 2t+R_0 &\le(26k+20)N+2\le(C_k/2-1)N\le m .
\end{align*}
For the differencing subgroups the relevant quantity is $d-m=r-1$, since we need $d+\beta-t+J+R_0\le m$. Indeed,
\[
 d-m+\beta+J+R_0\le(6k+4)N+2\le t.
\]
The two displays before the last one need only $C_k\ge2k(10k+11)+2$ and $C_k\ge52k+46$, which $C_k=1000(k+1)^2$ satisfies with room to spare, and the factor $10(k+1)$ in $t$ ensures $t>2r$ and the last display; we have not tried to optimise these choices. It follows that $\theta\ge N/(2\cdot8^b)$ in~\eqref{eq:finite}. Since $N\ge n/(2C_k)$ for $n\ge C_k$, we obtain
\[
 |\E_F f(F)|\ll_k n^{2k+1}q^{-n/(4C_k8^b)} .
\]
For fixed $a,\varepsilon>0$ the quantity $n^a q^{-\varepsilon n}\le n^a 2^{-\varepsilon n}$ tends to zero uniformly in $q$, and spending half the exponent to absorb the polynomial and the implied constant proves the result for $b=k+1$ and for $b=b_k$ respectively.
\end{proof}

Taking $c_i=1$ and $z_i=h_i$ proves the M\"obius case of Theorem~\ref{thm:main}, and the next calculation gives the exponents in Theorem~\ref{thm:rates}.

\subsection{Small orders and the endpoint constraints}
For $\beta=0$ and $t_i=t$, we first determine how large $\theta$ can be under the degree constraints. The relation $m=(n-r+1)/2$ turns $2t+R_0\le m$ into $4t+4kH+r+3\le n$, while by~\eqref{eq:finite} one needs $t\ge 2\cdot8^{b_k}\theta$, $H\ge2\theta$ and $r\ge2\theta$. Hence
\[
 n\ge 4t+4kH+r+3\ge (8\cdot8^{b_k}+8k+2)\theta+3 .
\]
Write $\mathfrak d_k=8\cdot8^{b_k}+8k+2$. For $k=1,2$ put $N=\lfloor(n-16)/\mathfrak d_k\rfloor$ and take
\[
 H=2N,\qquad r=2N+((n+1)\bmod 2),\qquad
 J=8^{b_k}N,\qquad t=2J .
\]
Since $4t+4kH+r+3\le\mathfrak d_k N+4\le n$, the completion condition is satisfied and $kt\le2t\le m\le d$. To see that differencing leaves at least $J$ coefficients, it remains to check $r-1+R_0\le t-J$, which holds for $k=1,2$ and $N\ge1$ because the left side is at most $(4k+2)N+2$ and the right side equals $8^{b_k}N$. The two conditions on the supply of primes hold as soon as $N$ is large, and therefore $\theta=N>n/\mathfrak d_k-2$ and
\[
 |\E_F f(F)|\ll_k n^{2k+1}q^2 q^{-n/\mathfrak d_k}.
\]
For each $\delta<1/\mathfrak d_k$ put $\varepsilon=1/\mathfrak d_k-\delta$. As soon as $\varepsilon n\ge4$ the factor $q^2$ is at most $q^{\varepsilon n/2}$, so we still have half of the available saving to absorb the polynomial uniformly.

For $k\ge3$ this choice fails, because the Chinese remainder condition $kt\le m$ is no longer implied by $2t\le m$, and we use instead the following integer solution of the three linear constraints, written on the common scale $10^6$. Here $\bar t=\lfloor10^6/(4k+1)\rfloor$ and $\bar r=\lfloor10^6/(20k+5)\rfloor$, while $\bar H$ and $\bar J$ are simply admissible values; the table is justified only by the comparisons below and is not optimal.

For $k=3,4$ set $N=\lfloor n/10^6\rfloor$, multiply the four entries of the corresponding row by $N$, and add $((n+1)\bmod 2)$ to $r$ alone.
\[
 \begin{array}{c|rrrr}
 k&r&t&H&J\\\hline
 3&15384&76923&2849&37000\\
 4&11764&58823&1633&28500
 \end{array}
\]
Let $(\bar r,\bar t,\bar H,\bar J)$ denote a row of the table before multiplication by $N$. The three left hand sides to be compared with $n$ or $t$ are $4t+4kH+r+3$, $2kt+r-1$ and $r-1+J+2+2kH$: the first two are compared with $n$, the second being equivalent to $kt\le m$, and the third with $t$. Their coefficients of $N$ are
\[
 \begin{array}{c|rrr|r}
 k&4\bar t+4k\bar H+\bar r&2k\bar t+\bar r&\bar r+\bar J+2k\bar H&\bar t\\ \hline
 3&357264&476922&69478&76923\\
 4&273184&482348&53328&58823
 \end{array}
\]
The first two columns of coefficients are less than $10^6$ and the third is less than $\bar t$, so the parity adjustment and the constant terms change none of these comparisons for large $N$. Also $\bar r,\bar H<\bar t$ and $\bar J<\bar t/2$, and the minimum defining $\theta$ is attained by $J/8^{b_k}$, since $\bar J/8^{b_k}$ is smaller than $\bar r/2$ and $\bar H/2$. Consequently
\[
 \lim_{n\to\infty}\frac{\theta}{n}=
 \begin{cases}
 37000/(4096\cdot10^6)>8.72\cdot10^{-6},&k=3,\\
 28500/(32768\cdot10^6)>8.48\cdot10^{-7},&k=4.
 \end{cases}
\]
In each row the strict inequality leaves a fixed positive fraction of $n$ in the exponent for the polynomial prefactor in~\eqref{eq:finite}. This proves the M\"obius assertions of Theorem~\ref{thm:rates}.

\begin{remark}[Limits of the exponents]\label{rem:exponents}
The exponents in Theorem~\ref{thm:rates} reflect this choice of parameters. In the inequality $n\ge(8\cdot8^{b_k}+8k+2)\theta+3$ above, the factor $8^{b_k}$ comes from the $8^b$-th root in Proposition~\ref{prop:marked}, which in turn reflects three differences for each group, and with $b_1=1$ and $b_2=3$ it gives $\mathfrak d_1=74$ and $\mathfrak d_2=4114$. For a single M\"obius value Bienvenu and L\^e~\cite[Theorem~11, (38)]{BienvenuLe2019} obtain every exponent below $1/4$, so the case $k=1$ of Theorem~\ref{thm:rates} is far from optimal, and we have not tried to optimise the parameters for $k=3,4$.
\end{remark}

\section{Square divisors and the Liouville function}
\label{sec:lambda}
For a monic polynomial $G$ we have
\begin{equation}\label{eq:square}
 \lambda(G)=\sum_{a^2\mid G}\mu(G/a^2),
\end{equation}
where $a$ ranges over monic polynomials. To see how the zeros of $\mu$ affect this sum, we fix $P$ and write $e=v_P(G)$; the condition on $a$ gives $2v_P(a)\le e$, and a nonzero summand requires $e-2v_P(a)\in\{0,1\}$, so that
\[
 v_P(a)=\lfloor e/2\rfloor,\qquad
 v_P(G/a^2)=e\bmod 2 .
\]
This determines exactly one $a$ with nonzero summand, and the number of primes in its squarefree quotient has the same parity as $\Omega(G)$, which gives~\eqref{eq:square}. It follows that a truncation in the degree of $a$ either retains $\lambda(G)$ or gives zero.

We first prove the untwisted bound, with a truncation short enough that we may count all tuples of divisors before checking the compatibility of their congruences.

\begin{proposition}\label{prop:lambda}
Put $\kappa_k=1/(256kC_k8^{k+1})$. For distinct $h_i\in\V_n$ and all sufficiently large $n$ in terms of $k$ alone,
\[
 \left|\E_{F\in\M_n}\prod_i\lambda(F+h_i)\right|\le q^{-\kappa_k n}.
\]
\end{proposition}
\begin{proof}
Put $j_0=\lfloor4\kappa_kn\rfloor$ and replace each $\lambda(F+h_i)$ by
\[
 \sum_{\substack{a_i^2\mid F+h_i\\a_i\ {\rm monic}\\\deg a_i\le j_0}}
         \mu\big((F+h_i)/a_i^2\big).
\]
The two products differ by at most $1$, and only on the union of the events $a_i^2\mid F+h_i$ for some $\deg a_i>j_0$. For a given monic $a_i$ of degree $j$ there are $q^{n-2j}$ possible $F$ when $2j\le n$ and none otherwise, because addition of $h_i$ permutes $\M_n$; as there are $q^j$ choices of $a_i$, the error in the mean is at most
\[
 k\sum_{j>j_0} q^j q^{-2j}\le 2kq^{-j_0}.
\]
We expand the truncated product and fix a tuple $\mathbf a=(a_1,\ldots,a_k)$, with monic least common multiple $\Lambda=[a_1,\ldots,a_k]$ of degree $e$. The tuple contributes only on the simultaneous congruences
\[
 F\equiv-h_i\pmod{a_i^2}\qquad(1\le i\le k).
\]
No coprimality of the $a_i$ is assumed. If the congruences are compatible, any two solutions differ by a multiple of every $a_i^2$, hence by a multiple of $\Lambda^2$, and conversely adding a multiple of $\Lambda^2$ preserves all of them; there is therefore a unique solution $F_0$ of degree less than $2e$, with $F_0=0$ if $\Lambda=1$. Incompatible tuples contribute zero.

Since $e\le kj_0\le n/(4C_k)$, the remaining degree $\tilde n=n-2e$ is at least $n/2$, and all monic solutions of degree $n$ are uniquely of the form $F=F_0+\Lambda^2 X$ with $X\in\M_{\tilde n}$. For such $F$ the arguments of $\mu$ become
\[
 \frac{F+h_i}{a_i^2}=c_i^2X+z_i,\qquad
 c_i=\Lambda/a_i,\qquad z_i=(F_0+h_i)/a_i^2 .
\]
We check the hypotheses of Corollary~\ref{cor:slopes} at the new degree $\tilde n$. The polynomials $c_i$ are monic with $\deg c_i\le e\le n/(4C_k)\le \tilde n/C_k$, and $F_0+h_i$ has degree strictly less than $n$ even when $h_i$ has degree $n-1$. Thus
\[
 \deg z_i<n-2\deg a_i=\tilde n+2\deg c_i,\qquad
 \frac{z_i}{c_i^2}-\frac{z_j}{c_j^2}=\frac{h_i-h_j}{\Lambda^2}\ne0\quad(i\ne j).
\]
In particular the distinctness condition survives division by possibly different squares. Since $\tilde n\ge n/2$, we need only assume $n\ge2n_1(k)$ to invoke the corollary simultaneously for every tuple, and the normalised contribution of each compatible tuple is
\[
 q^{-2e}\E_{X\in\M_{\tilde n}}\prod_i\mu(c_i^2 X+z_i).
\]
The factor $q^{-2e}$ is the relative size of the class. We may drop it in an upper bound, because the absolute mean is at most $q^{-\eta_k \tilde n}$ and
\[
 2kj_0\le\frac{n}{32C_k8^{k+1}}
       \le\frac{\tilde n}{8C_k8^{k+1}}=\eta_k \tilde n .
\]
For each coordinate the number of choices is $\sum_{j=0}^{j_0}q^j\le2q^{j_0}$, so summing the absolute upper bound over all tuples costs at most
\[
 (2q^{j_0})^k q^{-2kj_0}=2^k q^{-kj_0}.
\]
Combining the truncation and the tuple sum, we obtain a bound of $(2^k+8k)q^{-j_0}$, where we have enlarged the constant to cover both terms. Once $4\kappa_kn\ge1$ we have $j_0\ge2\kappa_kn$, and $2^k+8k\le 2^{\kappa_kn}$ once $n$ is sufficiently large; this proves the assertion uniformly over all the fields.
\end{proof}

\subsection{Recovery of the Walsh coefficients}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:lambda} has no character in the sum, so we apply it at order $4k$ and recover the Walsh coefficients through a fourth moment. For $f=f_{\lambda,\bfh}$, expansion and character orthogonality give
\[
 \sum_{\gamma\in\widehat{\V_n}}|\widehat f(\gamma)|^4
   =q^{-3n}\!\!\sum_{x_1+x_2+x_3+x_4=0}\!\!
       f(x_1)f(x_2)f(x_3)f(x_4).
\]
Here the factor $q^{-3n}$ is the normalisation $q^{-4n}$ times the value $q^n$ of the character sum on the diagonal. In characteristic two each quadruple on the right has a unique representation $(x,x+u,x+v,x+u+v)$, and in particular
\[
 |\widehat f(\chi)|^4\le\sum_\gamma|\widehat f(\gamma)|^4
 =\E_{x,u,v} f(x)f(x+u)f(x+v)f(x+u+v).
\]
For fixed $u,v$ the shifts in the inner average over $x$ are
\[
 h_i,\quad h_i+u,\quad h_i+v,\quad h_i+u+v\qquad(1\le i\le k).
\]
Two shifts in the same column cannot agree, while equality between two different columns makes one of $u,v,u+v$ equal to some $h_i+h_j$, possibly with $i=j$. Each of these three random variables is uniform on $\V_n$ and each has at most $k^2$ forbidden values, so by the union bound the exceptional proportion is at most $3k^2q^{-n}$. On this set the inner average has absolute value at most $1$, and elsewhere Proposition~\ref{prop:lambda} applies with every shift still in $\V_n$, whence
\[
 |\widehat f(\chi)|^4\le 3k^2 q^{-n}+q^{-\kappa_{4k}n}.
\]
Since $\kappa_{4k}<1$, the last bound is at most $(3k^2+1)q^{-\kappa_{4k}n}\le q^{-\kappa_{4k}n/2}$ once $2^{\kappa_{4k}n/2}\ge3k^2+1$. Taking the fourth root and using Corollary~\ref{cor:slopes} for $\mu$ proves~\eqref{eq:main} with
\[
 \delta_k=\min\{\alpha_k,\kappa_{4k}/8\}.
\]
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rates}]
At one point there is no need to pass through a fourth power. Translation by the shift permutes the monic layer and contributes a constant sign, so we may take the shift to be zero, and grouping~\eqref{eq:square} by the degree $j$ of the square divisor's root gives
\[
 \E_{F\in\M_n}\chi(F)\lambda(F)
 =\sum_{0\le j\le n/2}q^{-2j}
     \sum_{a\in\M_j}\E_{X\in\M_{n-2j}}\chi(a^2X)\mu(X).
\]
Here $X\mapsto\chi(a^2X)$ is again additive, with no need to exclude the trivial character. Choose $\delta<\delta_*<1/74$. By the case $k=1$ of the M\"obius estimate there is $e_0$, independent of the field, such that the one-point M\"obius mean against any additive character in degree $e\ge e_0$ is at most $q^{-\delta_* e}$; by the trivial bound, $q^{\delta_*(e_0+1)}q^{-\delta_* e}$ bounds it in every degree $e\ge0$. The $q^j$ choices for $a$ then give
\[
 \left|\E_{F\in\M_n}\chi(F)\lambda(F)\right|
 \le q^{\delta_*(e_0+1)} q^{-\delta_* n}\sum_{0\le j\le n/2}q^{(2\delta_*-1)j}.
\]
Since the geometric sum is at most $(1-2^{2\delta_*-1})^{-1}$, the factor $q^{\delta_*(e_0+1)}$ and this fixed constant are absorbed by $q^{(\delta_*-\delta)n}$ at a threshold independent of the field.
\end{proof}

\section{Uniformity and affine restrictions}
\label{sec:apps}
For $s\ge1$ and a real function $f$ on $\V_n$ we use the normalisation
\begin{equation}\label{eq:cube}
 \|f\|_{U^s}^{2^s}
 =\E_{u_1,\ldots,u_s\in\V_n}\E_{x\in\V_n}
   \prod_{\omega\in\Ftwo^s} f(x+\omega\cdot\mathbf u).
\end{equation}
This is the Gowers norm~\cite{Gowers2001} in the normalisation of~\cite{GreenTao2010,TaoVu2006}. For $s=1$ the square root gives $|\E f|$, and in general, fixing the first $s-1$ directions and averaging over $x,u_s$ gives the square of the mean of $\Delta_{(u_1,\ldots,u_{s-1})}f$, so the right hand side is always nonnegative.

\begin{corollary}\label{cor:gowers}
Let $k,s\ge1$. If the shifts satisfy the hypotheses of Theorem~\ref{thm:main} and $n$ is sufficiently large in terms of $k,s$, then for either $\nu$,
\begin{equation}\label{eq:gowers}
 \|\fg\|_{U^s}^{2^s}
 \le q^{-\min(\alpha_{k2^s},\kappa_{k2^s})n}+k^2 2^s q^{-n}.
\end{equation}
The same bound holds for $|\E_x\fg(x)(-1)^{\Psi(x)}|^{2^s}$ for every Boolean phase $\Psi:\V_n\to\Ftwo$ of degree less than $s$, in the sense that its $s$-fold additive differences vanish.
\end{corollary}
\begin{proof}
For each $\mathbf u$ the inner sum in~\eqref{eq:cube} is the correlation at the tuple indexed by pairs $(i,\omega)$, namely
\[
 h_{i,\omega}=h_i+\omega\cdot\mathbf u,\qquad
 \omega\cdot\mathbf u=\sum_{j=1}^s\omega_j u_j .
\]
All these shifts belong to $\V_n$. If the map $(i,\omega)\mapsto h_{i,\omega}$ is injective, Corollary~\ref{cor:slopes} with all $c_i=1$ or Proposition~\ref{prop:lambda} at order $k2^s$ bounds the inner mean in absolute value by $q^{-\min(\alpha_{k2^s},\kappa_{k2^s})n}$; we may choose the tuple after fixing the directions because the threshold does not depend on the shifts.

Suppose that $h_{i,\omega}=h_{j,\tilde\omega}$ for two different pairs. If $\omega=\tilde\omega$ then $h_i=h_j$, a contradiction, so $\mathbf e=\omega+\tilde\omega$ is nonzero and
\[
 \sum_{\ell=1}^s e_\ell u_\ell=h_i+h_j.
\]
For each fixed $i,j,\mathbf e$ we select an index with $e_\ell=1$; there is exactly one value of $u_\ell$ for each choice of the other $s-1$ directions, and the exceptional set is therefore covered by at most $k^2 2^s$ sets of $q^{n(s-1)}$ tuples each. This count includes $i=j$, which accounts for degenerate cubes already present in a single translate, and it counts a difference of vertices only once for each $i,j$, however many pairs of vertices yield that difference. Dividing by $q^{ns}$ and bounding the inner mean on the exceptional set by $1$ proves~\eqref{eq:gowers}.

For the phase assertion let $g(x)=\fg(x)(-1)^{\Psi(x)}$. By the Gowers--Cauchy--Schwarz argument~\cite{Gowers2001,GreenTao2010}, iterated Cauchy--Schwarz in the directions gives $|\E g|^{2^s}\le\|g\|_{U^s}^{2^s}$. Since the phase on an $s$-cube is
\[
 \prod_{\omega\in\Ftwo^s}(-1)^{\Psi(x+\omega\cdot\mathbf u)}
 =(-1)^{\sum_{\omega\in\Ftwo^s}\Psi(x+\omega\cdot\mathbf u)}=1 ,
\]
we have $\|g\|_{U^s}=\|\fg\|_{U^s}$, as required.
\end{proof}

For $s=2$ we can instead use the Walsh bound at the original order, since orthogonality and Parseval give (see~\cite{TaoVu2006})
\[
 \|\fg\|_{U^2}^4=\sum_{\chi}|\widehat{\fg}(\chi)|^4
 \le\|\widehat{\fg}\|_\infty^2\,\E_x|\fg(x)|^2
 \le\|\widehat{\fg}\|_\infty^2 .
\]

\begin{corollary}\label{cor:affine}
Let $\nu$ and the pairwise distinct shifts $h_i\in\V_n$ be as in Theorem~\ref{thm:main}. For $n\ge n_0(k)$, let $\mathcal H\le\V_n$ be any additive subgroup. Then for every $x_0\in\V_n$ and every character $\xi$ of $\mathcal H$,
\begin{equation}\label{eq:affine}
 \left|\E_{x\in \mathcal H}\xi(x)\fg(x_0+x)\right|
 \le [\V_n:\mathcal H]\, q^{-\delta_k n}.
\end{equation}
In particular, for an $\Fq$-affine space of codimension at most $(\delta_k-\varepsilon)n$ this is at most $q^{-\varepsilon n}$, for $0<\varepsilon<\delta_k$.
\end{corollary}
\begin{proof}
By orthogonality of the characters of $\V_n$, the Fourier inversion formula $\fg(y)=\sum_{\gamma}\widehat{\fg}(\gamma)\gamma(y)$ holds. We insert it at $y=x_0+x$, multiply by $\xi(x)$ and average over $\mathcal H$, which gives
\[
 \sum_{\gamma\in\widehat{\V_n}}\widehat{\fg}(\gamma)\gamma(x_0)
       \frac{\Xi(\gamma)}{|\mathcal H|},\qquad
 \Xi(\gamma)=\sum_{x\in \mathcal H}\xi(x)\gamma(x).
\]
By orthogonality on $\mathcal H$, $\Xi(\gamma)=|\mathcal H|$ if $\gamma|_{\mathcal H}=\xi$ and $\Xi(\gamma)=0$ otherwise, and exactly $[\V_n:\mathcal H]$ characters $\gamma$ restrict to $\xi$. Applying~\eqref{eq:main} term by term proves~\eqref{eq:affine}. For a $K$-linear subspace of codimension $j$ one has $[\V_n:\mathcal H]=q^j$, and hence $[\V_n:\mathcal H]\,q^{-\delta_k n}\le q^{-\varepsilon n}$ when $j\le(\delta_k-\varepsilon)n$.
\end{proof}

For example, prescribing $j$ coefficients costs $q^j$, and the same holds for a fixed residue class modulo any monic polynomial of degree $j\le n$, since the relevant subgroup consists of its multiples in $\V_n$. Prescribing all but the bottom $n-j$ coefficients gives a short interval of size $q^{n-j}$, so Corollary~\ref{cor:affine} applies to intervals of size $q^{(1-\delta_k+\varepsilon)n}$ and says nothing about much shorter ones. Indeed, Chen~\cite{Chen2026Char2MobiusChowla} shows, for every power $q$ of $2$, that on certain intervals in which only the three lowest coefficients vary, two-point correlations with constant shifts need not cancel.

\section{Formal verification}
\label{sec:formal}
The Lean~4 development is the tag \texttt{v0.8.1-extensions} of~\cite{Du2026} (commit \texttt{21f9b7e}). It consists of the modules of version 0.8.1 together with two additional modules, \path{ExtensionThreshold} and \path{ExtensionAffine}, in the same namespace \path{SuperPolyChar2}. The odd degree trace formula is imported from the formalisation accompanying~\cite{WDS2026}. The correspondence below gives the principal declarations.
\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.20\linewidth}>{\raggedright\arraybackslash}p{.76\linewidth}@{}}
\toprule
Result & Module or declaration \\
\midrule
\eqref{eq:loc}, \eqref{eq:remove} & \path{Part41e.odd_row_on_class}\newline \path{Part41a.remove_invariant_bins}\\
\eqref{eq:complete}, \eqref{eq:marked} & \path{Part41cTargetCubic}\newline \path{Part41g.good_marked_product}\newline \path{Part41n.marked_dilated_walsh}\\
\eqref{eq:variance}, \eqref{eq:finite} & \path{Part41bDistinctWitnessMoments}\newline \path{Part41k.finite_schedule_bound}\newline \path{Part41n.dilated_full_finite_walsh}\\
\eqref{eq:dilated}, \eqref{eq:main} & \path{ExtensionThreshold.uniform_dilated_walsh}\newline \path{ExtensionThreshold.uniform_mobius_walsh}\newline \path{ExtensionAffine.uniform_spectra}\\
Theorem~\ref{thm:rates} & \path{Part44a.walsh_at_schedule_limit}\newline \path{ExtensionThreshold.uniform_mobius_explicit}\newline \path{ExtensionThreshold.uniform_mobius_optimized}\newline \path{ExtensionThreshold.uniform_liouville_optimized}\\
Proposition~\ref{prop:lambda}, \eqref{eq:main} & \path{ExtensionThreshold.uniform_liouville_chowla}\newline \path{ExtensionThreshold.uniform_liouville_walsh}\\
\eqref{eq:gowers} & \path{ExtensionAffine.uniform_cube_power}\newline \path{ExtensionAffine.phase_cube_le}\\
\eqref{eq:affine} & \path{ExtensionAffine.uniform_affine_walsh}\newline \path{ExtensionAffine.uniform_subspace_exponential}\\
\bottomrule
\end{tabular}
\end{center}
In the uniform statements the degree threshold precedes the quantifier over fields. The phase in~\eqref{eq:gowers} is specified by vanishing additive differences. In~\eqref{eq:affine} the character is defined on the subgroup itself, and the proof sums the weights of its extensions by orthogonality.

\section*{AI Usage Statement}
Large language models were used to assist with the exploration of the proofs, the Lean formalization code, and the writing of the manuscript. The Lean declarations named in Section~\ref{sec:formal} have all been checked by the Lean~4 kernel and depend only on the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The author is responsible for the entire content of the paper.
\clearpage
\bibliographystyle{amsplain}
\bibliography{refs}
\end{document}